\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\eng}[3]{[#1,{}_{#2}\,#3]}

\title[Groups generated by mutually Engel periodic pairs]{Infinite groups generated by\\ mutually Engel periodic pairs}
\author{Chris Ozols}
\date{December 24, 2026}
\subjclass[2020]{20F05 (primary), 20F06, 20F45, 57M07 (secondary)}
\keywords{finitely presented groups, Engel conditions, diagrammatic reducibility, asphericity, Kourovka Notebook}

\begin{document}

\begin{abstract}
For positive integers $a$ and $b$ let $G(a,b)=\langle x,y\mid x=\eng xay,\ y=\eng ybx\rangle$, where $[u,v]=u^{-1}v^{-1}uv$ and commutators are iterated on the left. We prove that $G(a,b)$ is trivial if $\min(a,b)=1$ or $a=b=2$, and infinite in all other cases. This answers Problem 11.18 of the Kourovka Notebook, posed by R.~Brandl, and Problem 17.80, posed by O.~Macedo\'nska. In the infinite cases the group is torsion-free and acyclic and has geometric dimension~$2$. The proof distributes weights over the corners of spherical diagrams, and the finite list of inequalities that it needs is checked by a short computer program. The classification has been checked in Lean~4, including the computation. The proof was found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

We write $[u,v]=u^{-1}v^{-1}uv$, $\eng u1v=[u,v]$ and $\eng u{k+1}v=[\eng ukv,v]$. For integers $a,b\ge1$ let
\[
 G(a,b)=\langle x,y\mid x=\eng xay,\ y=\eng ybx\rangle .
\]
Two problems of the Kourovka Notebook~\cite{Kou} ask about these groups. Problem 11.18, posed by R.~Brandl, asks: ``Is $G(a,b)$ finite?'' It adds that $G(1,b)=1$ and $G(2,2)=1$, and that nothing is known about $G(2,3)$. Problem 17.80, posed by O.~Macedo\'nska, asks whether $M_n=G(n,n)$ is infinite for every $n>2$. We prove the following.

\begin{theorem}\label{thm:main}
Let $a,b\ge1$. If $\min(a,b)=1$ or $a=b=2$, then $G(a,b)$ is trivial. In all other cases $G(a,b)$ is infinite.
\end{theorem}

In particular, $G(2,3)$ is infinite, and $M_n$ is infinite for every $n>2$. The method gives more.

\begin{theorem}\label{thm:more}
Suppose that $a,b\ge2$ and $(a,b)\ne(2,2)$. Then the presentation complex of $\langle x,y\mid x=\eng xay,\ y=\eng ybx\rangle$ is aspherical. The group $G(a,b)$ is torsion-free and has geometric dimension $2$, and $H_n(G(a,b);\Z)=0$ for all $n\ge1$. The elements $x$, $y$ and $[x,y]$ have infinite order.
\end{theorem}

\subsection*{Background}
Elements $x,y$ with $x=\eng xay$ and $y=\eng ybx$ are called a \emph{mutually Engel periodic pair}, or mep-pair. Heineken~\cite{Hei00} studied them following a question of Brandl, whether every minimal simple group contains a nontrivial pair of this kind. The motivation in Problem 11.18 is a characterization of finite soluble groups by two-variable words, following Brandl and Wilson~\cite{BW88}. Such characterizations were later found with other words \cite{BGG06,BWW05}. Theorem~\ref{thm:main} does not say which finite groups are quotients of the groups $G(a,b)$.

Several facts about these groups were known. Heineken showed that $x$, $xy^{-1}$ and $y^{-1}$ are conjugate in every group generated by a mep-pair, and constructed mep-pairs in many groups $\SL(2,q)$. S{\l}anina and Tomaszewski \cite[Theorem~4]{ST07} showed that the quotient of $M_n$ by the relation $xyx=yxy$ is $\SL(2,5)$ if $5$ divides $n$ and is trivial otherwise; see also Quek, Wong and Wong~\cite{QWW13}. The same authors~\cite{QWW16} showed that every field $L$ has an extension $F$ of degree at most $6$ such that $\SL(2,F)$ contains a nontrivial mep-pair with $a=b$, and that $\SL(2,F)$ contains one with $a=b=5$ if the characteristic of $F$ is congruent to $\pm1$ modulo $5$. In a review of \cite{QWW13}, Brandl~\cite{BraRev} records ``the reviewer's conjecture'' that $G(5,5)\cong\SL(2,5)$. By Theorem~\ref{thm:more} this is not so, since $G(5,5)$ is infinite and torsion-free.

Some of the groups were known to be infinite. According to Ferudun~\cite{Fer26}, who relies on a review by A.~Abdollahi, a computation in \cite{QWW14} that is credited to the referee shows that $M_{18}$ is infinite. Ferudun proves that $G(a,b)$ is infinite whenever one of the numbers $18,20,26,28,30,42,44$ divides both $a$ and $b$. The same paper shows that $G(a,b)$ has no nontrivial homomorphism to $\mathrm{GL}(2,K)$ for any field $K$ when $a$ and $b$ are coprime. It leaves $G(2,3)$ and both general questions open.

\begin{remark}\label{rem:convention}
The convention for commutators matters. We use the one stated in \cite{Hei00} and \cite{ST07}, and in Problem 8.11 of \cite{Kou}. Put $[u,v]_+=uvu^{-1}v^{-1}$ and let $G_+(a,b)$ be defined by the same relations with $[\,,]_+$ in place of $[\,,]$. Then $G_+(2,b)$ is trivial for every $b\ge1$. To see this, let $c=[x,y]_+$. Then $yxy^{-1}=c^{-1}x$, and $x=[c,y]_+$ gives $ycy^{-1}=x^{-1}c=(yxy^{-1})^{-1}$. Hence $c=x^{-1}$, so $yxy^{-1}=x^2$ and $[y,x]_+=x$. If $b\ge2$ it follows that $y=1$, and if $b=1$ it follows that $y=x$. In both cases $x=1$ and $y=1$. Goryushkin \cite[pp.~54--55]{Gor13} reports, from a computer calculation, that a group denoted there by $G(2,3)$ is trivial. That article uses $uvu^{-1}v^{-1}$, and the longer relator in the printed command is not the one that either convention gives. So the calculation does not contradict Theorem~\ref{thm:main}.
\end{remark}

\subsection*{Outline}
Section~\ref{sec:finite} treats the trivial cases. Section~\ref{sec:method} recalls the notion of diagrammatic reducibility and a theorem of Corson and Trace, which reduces the infinite cases to a statement about maps from the sphere to a presentation complex. Section~\ref{sec:families} excludes reduced spheres by weights on corners for $a,b\ge3$ and for $a=2$, $b\ge4$, with two small tables that are printed there. Section~\ref{sec:23} treats $G(2,3)$, for which our certificate uses $4222$ weights and transfers. The data and the program that checks all inequalities are ancillary files of this paper; see Section~\ref{sec:files}.

\section{The trivial cases}\label{sec:finite}

Exchanging $x$ and $y$ shows that $G(a,b)\cong G(b,a)$.

\begin{proposition}\label{prop:trivial}
The groups $G(1,b)$, $G(a,1)$ and $G(2,2)$ are trivial.
\end{proposition}

\begin{proof}
Let $a=1$. Then $[x,y]=x$, so $[y,x]=x^{-1}$ and $\eng y2x=1$. If $b\ge2$, then $y=\eng ybx=1$. If $b=1$, then $y=x^{-1}$. In both cases $x=[x,y]=1$, and so $y=1$.

Let $a=b=2$ and $c=[x,y]$. Then $y=[c^{-1},x]$ and $x=[c,y]$. The first equation gives $cxc^{-1}=xy^{-1}$. The second gives $c^{-1}yc=yx^{-1}$, so $y=(cyc^{-1})(cxc^{-1})^{-1}$ and $cyc^{-1}=y\cdot xy^{-1}$. Put $w=y^{-1}xy^{-1}$. Then
\[
 c=c\,[x,y]\,c^{-1}=[xy^{-1},yxy^{-1}]=w^{-1}[x,y]\,w=w^{-1}cw ,
\]
so $c$ commutes with $w$. On the other hand,
\[
 cwc^{-1}=(yxy^{-1})^{-1}(xy^{-1})(yxy^{-1})^{-1}=yx^{-1}y^{-2}.
\]
Therefore $yx^{-1}y^{-2}=y^{-1}xy^{-1}$, that is, $y^2=xyx$. This gives $y^{-1}x=yx^{-1}y^{-1}$, so $c=x^{-1}(y^{-1}x)y=x^{-1}yx^{-1}$. Substituting this in $x=c^{-1}y^{-1}cy$ gives
\[
 x=xy^{-1}x\cdot y^{-1}\cdot x^{-1}yx^{-1}\cdot y ,
\]
so $y^{-1}xy^{-1}x^{-1}yx^{-1}y=1$. This word is conjugate to $y^{-1}x^{-1}y$, so $x=1$, and then $y=[c^{-1},x]=1$.
\end{proof}

\section{Reduced spheres and weights on corners}\label{sec:method}

\subsection{Diagrammatic reducibility}
Let $X$ be the presentation complex of a finite presentation with cyclically reduced relators. It has one vertex, an oriented loop for each generator and a $2$-cell for each relator. A \emph{reduced sphere} over $X$ is a finite combinatorial cell structure on $S^2$ together with a map $S^2\to X$ that sends each open cell homeomorphically onto an open cell and is a local embedding away from the vertices. The complex $X$ is \emph{diagrammatically reducible} if there is no reduced sphere over it. This notion was introduced by Sieradski~\cite{Sie83} and studied by Gersten~\cite{Ger87}. An edge is a \emph{free face} if the boundaries of the $2$-cells traverse it exactly once in total.

\begin{theorem}[Corson and Trace {\cite[Corollary~2.3]{CT00}}]\label{thm:CT}
Let $X$ be the presentation complex of a finite presentation with at least one relator, and suppose that no edge of $X$ is a free face. If $X$ is diagrammatically reducible, then $X$ is aspherical, and $\pi_1(X)$ is infinite and torsion-free.
\end{theorem}

For asphericity they refer to Gersten~\cite{Ger87}. The group is infinite for the following reason. By \cite[Theorem~2.4]{CT00}, every finite subcomplex of the universal cover of $X$ collapses to a graph. If $\pi_1(X)$ were finite, this would apply to the whole universal cover, which is $2$-dimensional. But no collapse can begin there. Each edge of the universal cover is traversed by the boundaries of the $2$-cells as often as its image in $X$, so never exactly once, and at each vertex there are two ends of edges for every generator.

\subsection{Corners}
A relator $w=w_1w_2\cdots w_k$ has $k$ corners. Indices are read modulo $k$, and the $i$-th corner lies between the letters $w_{i-1}$ and $w_i$. For this corner $d$, let $P(d)$ and $N(d)$ be the previous and the next corner of $w$, and put
\[
 L(d)=w_{i-1}^{-1},\qquad R(d)=w_i .
\]
These are the letters that one reads when leaving the corner along its two sides. We write $-d$ for the same corner when $w$ is read backwards. Thus $L(-d)=R(d)$, $R(-d)=L(d)$, $N(-d)=-P(d)$ and $P(-d)=-N(d)$. We call $d$ and $-d$ \emph{signed corners}. Corners at different positions, or in different relators, are different.

Orient a reduced sphere and read the boundary of each face in the direction given by the orientation. Each corner of the sphere then becomes a signed corner. Go around a vertex so that each step crosses the side along which the reading of the current face leaves the vertex. If a step leads from $d$ to $e$, then
\begin{equation}\label{eq:step}
 R(d)=L(e)\quad\text{and}\quad e\ne-d .
\end{equation}
The first condition holds because both letters belong to the side that is crossed. If $e=-d$, then the two faces at this side are mapped to the same $2$-cell and are folded onto each other along the side, so the map is not a local embedding there. We write $d\to e$ if \eqref{eq:step} holds. The corners around a vertex form a nonempty closed walk for this relation. The two faces traverse the crossed side in opposite directions, so the step across the same side at its other end is
\begin{equation}\label{eq:opposite}
 P(e)\to N(d).
\end{equation}

\begin{lemma}\label{lem:count}
Let $S>0$. Suppose that real weights are given to the corners of a reduced sphere so that the weights at each vertex have sum at least $2S$. Then the sum of all weights is greater than $\sum_f(k_f-2)S$, where $f$ runs over the faces and $k_f$ is the number of sides of $f$.
\end{lemma}

\begin{proof}
Let $V$, $E$, $F$ be the numbers of vertices, edges and faces. Then $\sum_f(k_f-2)=2E-2F=2V-4$ by Euler's formula, and the sum of all weights is at least $2SV$.
\end{proof}

To show that $X$ is diagrammatically reducible we therefore give weights whose sum at each vertex is at least $2S$ and whose total is at most $\sum_f(k_f-2)S$.

\section{The families \texorpdfstring{$a,b\ge3$ and $a=2$, $b\ge4$}{a,b >= 3 and a = 2, b >= 4}}\label{sec:families}

Let $a,b\ge2$. We add a generator $c$ for $[x,y]$ and generators $u_2,\dots,u_{a-1}$ and $v_2,\dots,v_{b-1}$ for the intermediate commutators. Put $u_1=c$, $u_a=x$, $v_1=c^{-1}$ and $v_b=y$. Then $G(a,b)$ is presented by these generators and the relators
\begin{align*}
 r_0&=x^{-1}y^{-1}xyc^{-1},\\
 r_i&=u_i^{-1}y^{-1}u_iy\,u_{i+1}^{-1}\quad(1\le i<a),\\
 s_j&=v_j^{-1}x^{-1}v_jx\,v_{j+1}^{-1}\quad(1\le j<b).
\end{align*}
We call this the \emph{pentagon presentation}. Its relators are cyclically reduced words of length $5$. Every generator occurs at least twice in them, so no edge of the presentation complex is a free face.

We name the relators as follows. The relator $r_0$ is $R$. If $a,b\ge3$, then
\[
 r_1=A,\quad r_i=I\ (2\le i\le a-2),\quad r_{a-1}=D,\qquad s_1=B,\quad s_j=J\ (2\le j\le b-2),\quad s_{b-1}=E .
\]
If $a=2$ and $b\ge4$, then
\[
 r_1=A,\qquad s_1=B,\quad s_2=F,\quad s_j=J\ (3\le j\le b-2),\quad s_{b-1}=E .
\]
For a name $T$ and $0\le i\le4$ let $T_i$ be the corner just before the letter number $i+1$ of the relator $T$, and let $\overline{T_i}$ be the reversed corner $-T_i$. The names $I$ and $J$ can belong to several relators, so several signed corners can have the same name.

Table~\ref{tab:weights} gives, for each of the two families, an integer $S$, numbers $\alpha(T_i)$ and a function $W$ on unordered pairs of names of signed corners, where the two names may be equal. Put $\alpha(-d)=\alpha(d)$. We define the weight of a step $d\to e$ as
\begin{equation}\label{eq:omega}
 \omega(d\to e)=\alpha(d)+W\{d,-e\}-W\{P(e),-N(d)\} .
\end{equation}

\begin{table}[ht]
\small
\begin{tabular}[t]{@{}lrrrrr@{}}
\multicolumn{6}{@{}l}{$a,b\ge3$, \ $S=10$}\\
\midrule
 & \multicolumn{5}{c@{}}{$\alpha(T_0),\dots,\alpha(T_4)$}\\
$R$ & $9$ & $5$ & $5$ & $5$ & $6$\\
$A$ & $9$ & $6$ & $4$ & $6$ & $5$\\
others & $10$ & $5$ & $5$ & $5$ & $5$
\end{tabular}
\qquad\qquad
\begin{tabular}[t]{@{}lrrrrr@{}}
\multicolumn{6}{@{}l}{$a=2$, $b\ge4$, \ $S=54$}\\
\midrule
 & \multicolumn{5}{c@{}}{$\alpha(T_0),\dots,\alpha(T_4)$}\\
$R$ & $37$ & $40$ & $29$ & $25$ & $31$\\
$A$ & $37$ & $27$ & $27$ & $27$ & $44$\\
$B$ & $45$ & $30$ & $30$ & $24$ & $33$\\
$F$ & $48$ & $27$ & $27$ & $33$ & $27$\\
$E$ & $52$ & $27$ & $27$ & $27$ & $29$\\
$J$ & $54$ & $27$ & $27$ & $27$ & $27$
\end{tabular}

\bigskip
\begin{tabular}[t]{@{}l@{\ \ }r@{\qquad}l@{\ \ }r@{}}
$A_0\,B_2$&$-8$&$B_0\,\overline{R_0}$&$-4$\\
$A_1\,R_1$&$-6$&$B_1\,R_0$&$-4$\\
$A_1\,\overline{R_4}$&$-2$&$B_1\,\overline{R_3}$&$-4$\\
$A_2\,B_0$&$-6$&$B_3\,\overline{R_1}$&$2$\\
$A_3\,R_3$&$2$&$\overline{D_0}\,E_3$&$-10$
\end{tabular}\qquad\qquad
\begin{tabular}[t]{@{}l@{\ \ }r@{\qquad}l@{\ \ }r@{\qquad}l@{\ \ }r@{}}
$A_0\,B_2$&$28$&$A_2\,B_0$&$-18$&$B_1\,\overline{R_3}$&$8$\\
$\overline{A_0}\,\overline{B_2}$&$13$&$A_3\,\overline{E_0}$&$-22$&$B_3\,\overline{F_2}$&$22$\\
$\overline{A_0}\,B_3$&$21$&$A_3\,\overline{R_2}$&$30$&$B_3\,F_3$&$22$\\
$\overline{A_0}\,E_3$&$-13$&$B_0\,\overline{R_0}$&$-16$&$B_3\,\overline{R_1}$&$51$\\
$\overline{A_0}\,\overline{F_2}$&$-15$&$\overline{B_0}\,F_2$&$-10$&$B_3\,R_2$&$22$\\
$\overline{A_0}\,R_2$&$-15$&$B_1\,\overline{B_4}$&$-28$&$\overline{E_0}\,R_3$&$4$\\
$A_1\,E_4$&$15$&$B_1\,\overline{E_4}$&$6$&$F_1\,R_0$&$15$\\
$A_1\,R_1$&$-6$&$B_1\,F_1$&$2$&$F_1\,\overline{R_3}$&$-2$\\
$A_1\,\overline{R_4}$&$-4$&$B_1\,R_0$&$-7$&$R_0\,\overline{R_3}$&$15$
\end{tabular}
\medskip
\caption{The weights for the two families. The lower part lists the values of $W$ for the first family (left) and the second family (right). An entry $T_i\,U_j$ followed by $n$ means that $W\{T_i,U_j\}=n$. Pairs that are not listed have $W=0$.}\label{tab:weights}
\end{table}

\begin{proposition}\label{prop:walks}
Let $a,b\ge3$, or $a=2$ and $b\ge4$. In the pentagon presentation of $G(a,b)$, every nonempty closed walk $d_1\to d_2\to\dots\to d_m\to d_1$ satisfies $\sum_i\omega(d_i\to d_{i+1})\ge2S$.
\end{proposition}

\begin{proof}
The weight of a step $d\to e$ depends only on the names of $d$ and $e$, because these determine the names of $N(d)$ and $P(e)$. Let $\Gamma$ be the directed graph whose vertices are the names of signed corners. It has an arc from one name to another if there is at least one step $d\to e$ between signed corners with these names in the pentagon presentation of some group of the family.

We claim that all arcs of $\Gamma$ already occur for $a,b\in\{3,4,5\}$ in the first family and for $b\in\{4,5,6\}$ in the second. Let $d\to e$ be a step and let $g$ be the generator with $R(d)=L(e)=g^{\pm1}$. Suppose first that $g$ is $u_i$ with $2\le i\le a-1$ or $v_j$ with $2\le j\le b-1$. This generator occurs only in two consecutive relators of its sequence, as the last letter of the first and as the first and the third letter of the second. The pair of names of these two relators is one of $AI$, $II$, $ID$, $AD$, $BJ$, $JJ$, $JE$, $BE$ in the first family and one of $BF$, $FJ$, $FE$, $JJ$, $JE$ in the second, and each such pair occurs for the listed parameters. Suppose next that $g\in\{x,y,c\}$. The positions of $g$ in a relator depend only on the name of the relator. The two relators that contain $d$ and $e$ can be replaced by relators with the same names, and distinct relators by distinct ones, in a presentation with at most two relators named $I$ and at most two named $J$. This does not affect the condition $e\ne-d$. This proves the claim.

So $\Gamma$ is an explicit finite graph. For $a,b\ge3$ it has $70$ vertices and $416$ arcs, and for $a=2$, $b\ge4$ it has $60$ vertices and $356$ arcs. The least weight of a nonempty closed walk was computed exactly, in integers, with the Floyd--Warshall algorithm. It is $20$ in the first case and $108$ in the second, which is $2S$ in both cases.
\end{proof}

\begin{proposition}\label{prop:DR1}
Let $a,b\ge3$, or $a=2$ and $b\ge4$. The complex of the pentagon presentation of $G(a,b)$ is diagrammatically reducible.
\end{proposition}

\begin{proof}
Suppose that there is a reduced sphere. Give each of its corners the weight $\omega(d\to e)$, where $d$ is the corresponding signed corner and $d\to e$ is the step to the next corner at the same vertex. By Proposition~\ref{prop:walks}, the sum at each vertex is at least $2S$. In the sum of all weights, consider the two steps across the same edge at its two ends. By \eqref{eq:opposite} these are $d\to e$ and $P(e)\to N(d)$. Since $P(N(d))=d$ and $N(P(e))=e$, their terms $W$ in \eqref{eq:omega} cancel. The sum of all weights is therefore the sum of all $\alpha(d)$. The five numbers $\alpha(T_0),\dots,\alpha(T_4)$ have sum $3S$ for every $T$, so the total is $\sum_f3S=\sum_f(k_f-2)S$. This contradicts Lemma~\ref{lem:count}.
\end{proof}

\section{The group \texorpdfstring{$G(2,3)$}{G(2,3)}}\label{sec:23}

The method of Section~\ref{sec:families} fails for the pentagon presentation of $G(2,3)$: no choice of $\alpha$ and $W$ works, as an explicit dual solution in the files of \cite{run47} shows. We change the presentation, and we let the weight of a corner depend on more of the sphere around it.

\subsection{The presentation}
With $m=v_2$, the pentagon relators of $G(2,3)$ are
\[
 x^{-1}y^{-1}xyc^{-1},\qquad c^{-1}y^{-1}cyx^{-1},\qquad cx^{-1}c^{-1}xm^{-1},\qquad m^{-1}x^{-1}mxy^{-1}.
\] We add generators $p=x^{-1}c^{-1}$ and $q=yx^{-1}$ and use them to shorten the last three relators. This gives the presentation of $G(2,3)$ with generators $x,y,c,m,p,q$ and the six relators in Table~\ref{tab:rel}. The corners are numbered from $1$ to $23$. The relators are cyclically reduced and every generator occurs at least twice, so there are no free faces. We put $S=10^6$.

\begin{table}[ht]
\small
\begin{tabular}{@{}ll@{\qquad\qquad}ll@{}}
\toprule
relator & corners & relator & corners\\
\midrule
$x^{-1}y^{-1}xyc^{-1}$ & $1,2,3,4,5$ & $q^{-1}m^{-1}x^{-1}m$ & $14,15,16,17$\\
$py^{-1}cy$ & $6,7,8,9$ & $x^{-1}c^{-1}p^{-1}$ & $18,19,20$\\
$pxm^{-1}c$ & $10,11,12,13$ & $yx^{-1}q^{-1}$ & $21,22,23$\\
\bottomrule
\end{tabular}
\medskip
\caption{The presentation of $G(2,3)$. Each number is the corner just before the corresponding letter.}\label{tab:rel}
\end{table}

\subsection{Labels}
The file \file{small.json} contains three lists.
\begin{itemize}
\item The list \texttt{types} consists of $89$ closed walks $T_1,\dots,T_{89}$ of signed corners. Their lengths are between $3$ and $8$.
\item The list \texttt{splits} consists of $13$ triples $(i,j,\Theta)$ with $1\le i\le89$ and $\Theta\subset\{1,\dots,89\}$. The numbers $i$ are distinct. The $k$-th triple ($k=0,\dots,12$) defines a new label $i^*=90+k$. We put $o(i^*)=i$, and $o(z)=z$ for $0\le z\le89$.
\item The list \texttt{remember} consists of $173$ triples $(i,w,\varepsilon)$ with $\varepsilon\in\{0,1\}$.
\end{itemize}

Consider a reduced sphere. The \emph{type} $\tau(v)$ of a vertex $v$ is $i$ if the closed walk around $v$ is $T_i$ up to the choice of the starting point and up to reversal, where the reverse of $(d_1,\dots,d_m)$ is $(-d_m,\dots,-d_1)$. If there is no such $i$, then $\tau(v)=0$. The types $T_i$ are pairwise different in this sense. The \emph{label} $\rho(v)$ is defined as follows. If $\tau(v)=i$ and there is a triple $(i,j,\Theta)$ in \texttt{splits}, consider the edge at $v$ that is crossed between the entries $j$ and $j+1$ of $T_i$, where entries are counted from $0$ and cyclically. If the vertex at the other end of this edge has type in $\Theta$, then $\rho(v)=i^*$. In all other cases $\rho(v)=\tau(v)$. In particular $o(\rho(v))=\tau(v)$.

For a step sequence $a\to d\to b$ put $\nu(a,d,b)=(d,a,b)$ if $d>0$ and $\nu(a,d,b)=(-d,-b,-a)$ if $d<0$. This does not change when the orientation is reversed. If $i$ occurs in \texttt{splits}, then the triples $\nu(a,d,b)$ at the entries of $T_i$ are pairwise different, so the position of the edge in the definition of $\rho$ is unambiguous.

A vertex of type $i$ uses only part of the label $z$ of a neighbor. This part is the \emph{view} $\lambda_i(z)$. It is $0$ if \texttt{remember} has no entry $(i,o(z),\varepsilon)$. If there is such an entry, the view is $o(z)$ for $\varepsilon=0$ and $z$ for $\varepsilon=1$. For every split $(i,j,\Theta)$ and every $w\in\Theta$ there is an entry $(i,w,\varepsilon)$.

\subsection{Weights and transfers}
The file \file{weights.csv} contains a function $A$ with $2717$ values, as lines of six arguments and one value, and a function $B$ with $1505$ values, as lines of four arguments and one value. The numbers in a line are separated by spaces. Where $B$ is not listed it is $0$.

Let $d$ be a signed corner at the vertex $v$, let $a$ and $b$ be the corners before and after it in the walk around $v$, and let $v'$ and $v''$ be the other ends of the sides of $d$ that are crossed in the steps $a\to d$ and $d\to b$. Put $i=\tau(v)$. The weight of the corner is
\[
 A\bigl(\rho(v);\nu(a,d,b);\lambda_i(\rho(v')),\lambda_i(\rho(v''))\bigr)
\]
if $d>0$, and the last two arguments are exchanged if $d<0$. So the weight does not depend on the orientation of the sphere.

Next consider a side of a face $f$. In the reading of $f$, let the side lead from the corner $d$ at the vertex $u$ to the corner $N(d)$ at the vertex $w$, and let $d\to e$ be the step across this side at $u$. With $U=\rho(u)$ and $U'=\rho(w)$, the \emph{transfer} from $f$ across this side is
\begin{multline*}
 t=B(d,e,U,U')+B(-N(d),-P(e),U',U)\\
 {}-B(-e,-d,U,U')-B(P(e),N(d),U',U).
\end{multline*}
For the face on the other side of the edge, $(d,e,U,U')$ is replaced by $(P(e),N(d),U',U)$, which changes the sign of $t$. So the sum of all transfers over all faces and their sides is $0$.

\begin{proposition}\label{prop:local}
In every reduced sphere over the complex of Table~\ref{tab:rel}, the following hold.
\begin{enumerate}
\item[(i)] The sum of the weights at each vertex is at least $2S$.
\item[(ii)] For each face with $k$ sides, the sum of the weights of its corners minus the sum of the transfers across its sides is at most $(k-2)S$.
\end{enumerate}
\end{proposition}

\begin{proof}
Both parts are finite computations. The program assigns labels to the other ends of the edges at a vertex, or to the corners of a face, one by one. If the same vertex occurs several times, it can receive different labels. So the program checks more cases than can occur in a sphere.

(i) No vertex has degree $1$, because the relators are cyclically reduced. For degrees up to $9$, the program lists all closed walks up to starting point and reversal. There are $2780$ of them. For each walk of type $i\ne0$ and each edge at the vertex, crossed in a step $d\to e$, the vertex at the other end can be assigned the label $0$ and every label $z$ such that $T_{o(z)}$ or its reverse contains the step $P(e)\to N(d)$. By \eqref{eq:opposite} this includes the actual label. The assignment determines $\rho(v)$ and all views. The program finds the minimum of the sum of the weights over all assignments. At a vertex of type $0$ all views are $0$, so there is a single sum for each walk. The smallest sum over all walks of length up to $9$ is $2\,000\,281$.

A vertex of degree at least $10$ has type $0$, because the walks $T_i$ are shorter. So the weight of its corner $d$ is $A(0;\nu(a,d,b);0,0)$, which we call $\omega_0(a,d,b)$. Consider the $152$ pairs $(a,d)$ with $a\to d$. The program finds an integer function $\varphi$ on these pairs such that
\[
 \omega_0(a,d,b)+\varphi(a,d)-\varphi(d,b)\ge S/5
\]
for each of the $486$ step sequences $a\to d\to b$. Around a closed walk of length $m$ the values of $\varphi$ cancel, so the sum of the weights is at least $mS/5$, which is at least $2S$ for $m\ge10$.

(ii) Let the corners of the face be $d_1,\dots,d_k$ in the order of reading, and let $d_i\to e_i$ be the step across the side from $d_i$ to $d_{i+1}$. By \eqref{eq:opposite}, the step sequence at the $i$-th corner is $P(e_{i-1})\to d_i\to e_i$. For each of the six relators, in both directions of reading, the program runs through all choices of $e_1,\dots,e_k$. The $i$-th vertex can be assigned the label $0$ and every label $z$ for which $\nu(P(e_{i-1}),d_i,e_i)$ occurs in $T_{o(z)}$. If the edge that decides between $o(z)$ and $o(z)^*$ is a side of the face, only assignments that agree with the definition of $\rho$ are kept. If it is not, both labels are allowed. The labels of the $k$ vertices determine all weights and transfers of the face. There are $118\,309$ assignments for each direction of reading, and in each of them the inequality in (ii) holds, with a difference of at least $294$.
\end{proof}

\begin{proposition}\label{prop:DR2}
The complex of the presentation in Table~\ref{tab:rel} is diagrammatically reducible.
\end{proposition}

\begin{proof}
In a reduced sphere, the sum of the weights at each vertex would be at least $2S$. Since the transfers have sum $0$, part (ii) of Proposition~\ref{prop:local} shows that the sum of all weights would be at most $\sum_f(k_f-2)S$. This contradicts Lemma~\ref{lem:count}.
\end{proof}

\section{Proofs of the theorems}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The trivial cases are Proposition~\ref{prop:trivial}. In all other cases we may exchange $a$ and $b$, so that $a,b\ge3$, or $a=2$ and $b\ge4$, or $(a,b)=(2,3)$. By Propositions~\ref{prop:DR1} and~\ref{prop:DR2}, $G(a,b)$ is the fundamental group of a finite presentation complex $X$ that is diagrammatically reducible and has no free faces. By Theorem~\ref{thm:CT} the group is infinite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:more}]
We again exchange $a$ and $b$ if necessary and use the complex $X$ from the last proof. By Theorem~\ref{thm:CT}, $X$ is aspherical and $G=G(a,b)$ is torsion-free. Let $Y$ be the presentation complex of $\langle x,y\mid x=\eng xay,\ y=\eng ybx\rangle$. We obtain $X$ from $Y$ in two kinds of steps. The first adds a new generator $g$ and a relator $g^{-1}w$, where $w$ is a word in the old generators. This is an elementary expansion of the complex. The second uses such a relator to replace $w$ by $g$, or $w^{-1}$ by $g^{-1}$, in another relator. This changes the attaching map of a $2$-cell by a homotopy in the rest of the complex. Both kinds of steps preserve the homotopy type. So do free reduction and cyclic permutation of a relator, which change its attaching map by a homotopy, and inversion, which gives a homeomorphic complex. Hence $Y$ is aspherical.

The group $G$ is perfect, because $x$ and $y$ are commutators, and it is nontrivial. A nontrivial free group is not perfect, so $G$ is not free and its geometric dimension is $2$. We have $H_n(G;\Z)=H_n(Y;\Z)$, which vanishes for $n\ge3$, and $H_1(G;\Z)=0$. The group $H_2(Y;\Z)$ is free abelian, and since $Y$ has Euler characteristic $1-2+2=1$, its rank is $0$.

Finally, if $x=1$, then $y=\eng ybx=1$, and if $y=1$, then $x=1$. If $[x,y]=1$, then $x=\eng xay=1$. As $G$ is nontrivial and torsion-free, the elements $x$, $y$ and $[x,y]$ have infinite order.
\end{proof}

\begin{remark}
For $a,b\ge3$ there is a second proof that $[x,y]$ has infinite order \cite{run45}. It uses another table of weights and applies them to a planar diagram whose boundary is a power of $[x,y]$, so it does not need Theorem~\ref{thm:CT}. This was the first of the two runs described in Section~\ref{sec:provenance}, and it already answers Problem 17.80.
\end{remark}

\section{The program and the data}\label{sec:files}

The computations in Propositions~\ref{prop:walks} and~\ref{prop:local} are done by the program \file{check.py}. It reads the two data files \file{small.json} and \file{weights.csv} described in Section~\ref{sec:23}; the tables of Section~\ref{sec:families} are contained in the program. It needs only Python~3.8 or later, uses exact integer arithmetic and runs in a few seconds. With the three files in one folder, the command is
\begin{center}
\texttt{python3 -I check.py}
\end{center}
The files are ancillary files of this paper on Hexagon, and the \TeX{} source contains them in full. Their SHA-256 values are as follows.
\begin{center}\footnotesize
\begin{tabular}{@{}ll@{}}
\file{check.py}&\texttt{f00029e8871b179fab1a69569e0f583051be79d24ff4761dbdad6f9b87baf250}\\
\file{small.json}&\texttt{e8e0b80d076b655812d9b2919d3b1055e5e866b3fcecd4e130f6f8ca8d27b5aa}\\
\file{weights.csv}&\texttt{199ea4285612ddbec0deacec4b0b14e0ab8e5ab441b2016920adac6d3108473b}
\end{tabular}
\end{center}
The inequalities in Propositions~\ref{prop:walks} and~\ref{prop:local} were also checked by the programs \file{verify.py} and \file{audit.py} of \cite{run47}, which were written separately from \file{check.py}. The first checks everything. The second repeats, for $G(2,3)$, the checks of the faces and of the vertices of type $i\ne0$. All results agree. The weights themselves were found by linear programming and rounded to integers. The proof does not depend on how they were found.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been checked in Lean~4 with Mathlib. The formal statement says that for all integers $a,b\ge1$ the group with the presentation above is finite if and only if $\min(a,b)=1$ or $a=b=2$, and that it is trivial in these cases. It has no other hypotheses. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and the finite computations are carried out inside Lean. The formal proof of infiniteness differs from the one given here. It does not use Theorem~\ref{thm:CT}. Instead it extends the weights to planar diagrams with boundary and, after interchanging the generators where necessary, rules out that a positive power of $x$ represents the identity in the auxiliary presentations. Lean checks the resulting inequalities itself and does not rely on \file{check.py}. Theorem~\ref{thm:more} has not been formalized. The files are available at \url{https://coldharvest.io/run/47}. A separate Lean proof of the case $a,b\ge3$, which shows that $[x,y]$ has infinite order, is at \url{https://coldharvest.io/run/45}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems. The proof of the classification comes from two runs of ColdHarvest, a public record of AI attempts on open problems.
\begin{itemize}
\item In run 45, on Problem 17.80, GPT-6.3 Astra (OpenAI) proved that $[x,y]$ has infinite order for $a,b\ge3$ and wrote the Lean proof. Claude Fable 5.2 (Anthropic) worked on the problem in parallel, with partial results, and reviewed the proof and the formal statement.
\item In run 47, on Problem 11.18, GPT-6.3 Astra found a proof of the full classification, including the weights and two of the checking programs. The run started with a hint which said that the case $a,b\ge3$ was settled by run 45 and that $G(2,b)$ was open for $b\ge3$. The proof does not use run 45. Claude Fable 5.2 worked in parallel, with partial results, and reviewed the proof.
\item Claude Fable 5.2 wrote the Lean proof of Theorem~\ref{thm:main}. The proof given here that $G(2,2)$ is trivial is taken from it. GPT-6.3 Astra corrected the restatement of the theorem, merged the files, made the computations faster and compared the formal statement with the problem.
\item Claude Opus 5.6 (Anthropic) drafted the text of this paper from those sources. It wrote \file{check.py}, and it added Theorem~\ref{thm:more} and the remark on Brandl's conjecture. GPT-6.3 Astra checked the draft, and several statements were made more precise as a result.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proof.

\subsection*{Earlier work}
The closest earlier work that we know of is Ferudun's paper \cite{Fer26}, discussed in the introduction. We know \cite{QWW13} and \cite{QWW14} only from reviews and from the account in \cite{Fer26}, and \cite{QWW16} only from its abstract. We found no earlier complete classification for Problem 11.18 and no earlier full solution of Problem 17.80 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists both problems without a solution. We would be glad to hear of any work that we missed.


\end{document}